\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=154mm,top=29mm,bottom=30mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,65,80}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Prescribing gaps between sums of two squares},
  pdfauthor={Wenxuan Chen},
  pdfsubject={Gaps between consecutive integers represented by the sum of two squares},
  pdfkeywords={sums of two squares, large gaps, binary quadratic forms, covering, sieve methods}}
\newcommand{\papertitle}{Prescribing gaps between sums of two squares}
\newcommand{\authorname}{Wenxuan Chen}
\newcommand{\orcidid}{0009-0007-1108-7147}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\B}{\mathcal B}
\newcommand{\Bp}{\mathcal B_{\!*}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\bq}{\boldsymbol q}
\newcommand{\bp}{\boldsymbol p}
\newcommand{\dist}[1]{\left\lVert #1\right\rVert}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\Gscale}{\log X\,\frac{\log_3 X}{\sqrt{\log_4 X}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries \papertitle\par}
  \vspace{10pt}
  {\large\authorname\par}
  \vspace{3pt}
  {\small\href{https://orcid.org/\orcidid}{ORCID \orcidid}\par}
  \vspace{4pt}
  {\small 13 December 2026\par}
\end{center}

\begin{abstract}
For an absolute constant $c>0$ and all sufficiently large $X$, every
positive integer up to $c\log X\,(\log_3 X)/\sqrt{\log_4 X}$ occurs
as a gap between consecutive sums of two squares in $(X/2,X)$ at least
$X^{1-o(1)}$ times. Here $\log_j$ is the $j$th iterated natural logarithm.
The proof constructs a weight for simultaneous divisibility conditions
and estimates its average in progressions of modulus up to $X^{1-\delta}$.
A second moment argument recovers the primes in a set of slots from
two rational frequencies. Repeated differencing retains both centered
factors whenever their sampled primes differ. A sieve then imposes
representability at both endpoints.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let
\[
 \B=\{x^2+y^2\mid x,y\in\Z\},\qquad
 \Bp=\{x^2+y^2\mid x,y\in\Z,\ \gcd(x,y)=1\}.
\]
Write $b_1<b_2<\dots$ for the positive elements of $\B$, counted once
each. We study
\[
 G(X)=\max_{X/2<b_i<b_{i+1}<X}(b_{i+1}-b_i),
\]
with the maximum of the empty set taken to be zero.
Write $\log_1 x=\log x$ and $\log_{j+1}x=\log(\log_j x)$ whenever
these expressions are defined.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that for all sufficiently
large $X$ and every integer
\begin{equation}\label{eq:range}
 1\le d\le c\,\Gscale,
\end{equation}
there are at least $X^{1-o(1)}$ distinct integers $n$ for which
\begin{equation}\label{eq:gap}
 X/2<n-d<n<X,\qquad n-d,n\in\B,\qquad (n-d,n)\cap\B=\varnothing.
\end{equation}
We may require $n\in\Bp$. If $d\not\equiv2\pmod4$, we may also require
$n-d\in\Bp$.
\end{theorem}

The restriction on simultaneous primitivity is necessary. A pair of
coprime coordinates has at least one odd coordinate, so a primitive
sum of two squares is congruent to $1$ or $2$ modulo $4$.

The $o(1)$ is uniform in $d$. In particular, the same $c$ works
for the lower bound $X^{1-\eta}$ for every fixed $\eta>0$ once $X$
is sufficiently large in terms of $\eta$.

\begin{corollary}\label{thm:diverge}
We have
\[
 G(X)\gg\Gscale,\qquad
 \lim_{X\to\infty}\frac{G(X)}{\log X}=+\infty.
\]
\end{corollary}

\paragraph{Earlier work.}
Erd\H{o}s \cite{Erdos} obtained infinitely many gaps of size
$\gg\log b_i/\sqrt{\log_2 b_i}$. Richards \cite{Richards} proved
\[
 \limsup_{i\to\infty}\frac{b_{i+1}-b_i}{\log b_i}\ge \frac14 .
\]
Dietmann, Elsholtz, Kalmynin, Konyagin and Maynard
\cite[Theorem~1]{DEKKM} raised the constant to $390/449$.
Corollary~\ref{thm:diverge} gives an unbounded factor in the lower bound
and holds in every sufficiently large dyadic interval. This addresses
the lower bound in Erd\H{o}s problem~222 \cite{Bloom}. The order of
magnitude of the largest gap remains open.

For prescribed gaps, Br\"udern and Dietmann
\cite[Theorem~1.1]{BD} proved a lower bound $\gg_{d,\varepsilon}
X^{1-\varepsilon}$ up to $X$ for each fixed admissible $d$ in the more
general setting of binary quadratic forms. For $x^2+y^2$ every $d$ is
admissible. Indeed, an odd integer is a difference of two squares,
and an even integer is the sum of two odd integers.
The uniformity in the growing range \eqref{eq:range} is essential here.
A related question concerns how often a short interval misses $\B$.
Ding, Li and Zhang \cite[Theorem~1.3]{DLZ} give a positive proportion
of such intervals at each fixed multiple of $\sqrt{\log X}$. Their
count is over interval positions. In \eqref{eq:gap} both endpoints
are represented and each consecutive pair is counted once.

\paragraph{Method.}
Call a prime $p\equiv3\pmod4$ inert. If $p\mid x^2+y^2$, then
$p\mid x$ and $p\mid y$, since $-1$ is a nonsquare modulo $p$.
Thus an odd valuation at an inert prime excludes a positive integer
from $\B$. We write $p\parallel m$ when $p\mid m$ and $p^2\nmid m$.

We stop Richards' construction before its modulus becomes large.
For the remaining shifts we average over assignments of distinct
primes. The resulting weight is well distributed even when the
product of the assigned prime squares far exceeds $X$.
Sections~\ref{sec:mean}--\ref{sec:weight} establish this estimate.
For exact gaps a linear lower sieve at the endpoints is followed by
an upper sieve of dimension $3/2$ to remove pairs of large inert factors.

\section{A covering estimate}\label{sec:cover}
Fix $0<\delta<1/10$. Throughout the covering argument put
\begin{equation}\label{eq:scales}
 L=\log X,\quad J=\log L,\quad T=L/J,\quad
 D=\floor{\frac{\log J}{1000}},\quad b=\floor{\frac{\delta T}{1000}} .
\end{equation}
All estimates hold for sufficiently large $X$ depending on $\delta$.
We use the prime number theorem and Mertens' estimates for the fixed
classes modulo four \cite{MV}.

\begin{theorem}\label{thm:cover}
Let $\cL\subseteq[1,LJ^2]\cap\Z$ have size $t\le Db$. There are $t$
pairwise disjoint sets of inert primes above $LJ^2$, chosen independently
of the values of the labels. One may delete at most one prime from each
set. For every such choice there is a nonnegative weight $W(n)\le X^{o(1)}$,
supported on integers $n$ for which there are distinct primes $q_s$
from these sets with $q_s\parallel n-s$ for all $s\in\cL$. Uniformly for
$M\le X^{1-\delta}$ coprime to all remaining primes in the sets, every
class $a\bmod M$ and intervals $I$ of length comparable to $X$, we have
\begin{equation}\label{eq:cover}
 \sum_{\substack{n\in I\cap\Z\\ n\equiv a\bmod M}} W(n)
 =\frac{|I|}{M}\left(1+O\bigl(\exp(-T J^{2/3})\bigr)\right).
\end{equation}
\end{theorem}
In particular, $t\le10^{-7}\delta T\log J$ is permitted.
The prime sets may also avoid any prescribed $O(L)$ primes by the
construction in Section~\ref{sec:weight}.

\subsection{A short proof of divergence}
The qualitative conclusion of Corollary~\ref{thm:diverge} needs only
the following special case of Theorem~\ref{thm:cover}.
\begin{proposition}\label{prop:fixed}
Fix $K>0$. For all sufficiently large $X$, let $M$ be an odd positive
integer with $M\le X^{1/8}$ and let $S$ be a set of positive integers
satisfying
\[
 s\le K\log X\quad(s\in S),\qquad
 |S|\log_2 X\le K\log X .
\]
There is an integer $n$ with $2X/3<n<3X/4$ and $4n\equiv1\pmod M$
such that for every $s\in S$ some inert prime $q$ satisfies
$q\parallel n-s$.
\end{proposition}

\begin{proof}
Take $\delta=1/20$. Eventually $K T\le Db$ and $K L<LJ^2$.
Avoid the prime divisors of $M$ in choosing the prime sets and apply
\eqref{eq:cover} on $(2X/3,3X/4)$ in the class $4n\equiv1\pmod M$.
The sum is positive.
\end{proof}

\begin{proof}[Proof that \(G(X)/\log X\to\infty\)]
Fix a positive integer $k$, put $L=\log X$, $z=\floor{L/512}$ and
$d=kz$. For large $X$ we have $z\ge4k$, so $4d\le z^2$. Set
\[
 M=\prod_{\substack{p\le z\\p\ \mathrm{inert}}}
       \bigl(p^{1+\floor{\log z/\log p}}\bigr)^2 .
\]
Each factor is larger than $z^2$ and at most $z^4$.
The elementary bound $\pi(z)\log z\le4z$ for large $z$ gives
$\log M\le16z\le L/8$.

For $1\le s<d$, the number $4s-1$ is $3$ modulo $4$, so some inert
prime occurs in it to odd order. If such a prime $p$ is at most $z$,
then for every $n$ with $4n\equiv1\pmod M$ the same order occurs in
$4(n-s)$. Indeed, the power of $p$ in $M$ exceeds $4s-1$.
Take $S$ to consist of all the $s$ in this range for which $4s-1$
has a prime divisor $p>z$, allowing either residue class of $p$.
Writing $4s-1=pv$ gives $1\le v\le4k$, whence
\[
 |S|\le 4k\,\pi(4kz),\qquad
 |S|\log z\le64k^2z .
\]
Since $\log L\le 2\log z$ eventually, Proposition~\ref{prop:fixed}
applies with $K=128k^2$. Its integer $n$ satisfies
$(n-d,n)\cap\B=\varnothing$.

For large $X$ there are squares in $(X/2,n-d]$ and $[n,X)$,
since $d=O_k(\log X)$ and consecutive squares there are $O(\sqrt X)$
apart. Take the last element of $\B$ at most $n-d$ and the first
at least $n$. They are consecutive and lie in $(X/2,X)$. Hence
$G(X)\ge kz\ge (k/1024)\log X$. As $k$ is arbitrary, the result follows.
\end{proof}

\section{A mean estimate for independent prime samples}\label{sec:mean}
For $1\le i\le D$ put
\[
 \rho_i=J^{-1/10}\,32^{1-i},\qquad U_i=L^{\rho_i},\qquad
 A=TD(\log J)^2 .
\]
The choice of $D$ gives $\rho_D\ge J^{-1/8}$ and $2^D\le J^{1/100}$.
In particular
\begin{equation}\label{eq:scalelimits}
 Db\log J=o(A),\qquad A=o(TJ^{2/3}),\qquad
 TJ^{2/3}=o(2^{-D}b\rho_D J).
\end{equation}
For the last estimate the expression on the right is
$\gg_\delta T J^{1-1/8-1/100}$.

We have $D$ ordered blocks of at most $b$ slots each. Fix the order
inside each block as well. Empty blocks are allowed. A slot $a$ in
block $i$ has its own set $\cP_a$ of at least $U_i/J$ primes in
$[LU_i,2LU_i]$. All the sets are disjoint. Let $\E_{\bq}$ denote the
average over independent uniform choices of one prime $q_a$ from each
indicated set. We write $\E_q$ for the average in an individual slot.

\begin{lemma}\label{lem:mean}
For each slot $a$ in block $i$ and $q\in\cP_a$, let $g_{a,q}$ be
a complex function of period $q^2$, with $\abs{g_{a,q}}\le U_i$.
The reduction of its support modulo $q$ is contained in an arithmetic
progression $S_{a,q}$ of at most $LJ^2$ terms with nonzero step modulo
$q$. Put $\mu_{a,q}=q^{-2}\sum_{x\bmod q^2}g_{a,q}(x)$.
For each interval $I$ of length $N\ge X^{3\delta/4}$,
\begin{equation}\label{eq:mean}
 \left|\frac1N\sum_{x\in I\cap\Z}\prod_a \E_q g_{a,q}(x)
                    -\prod_a \E_q\mu_{a,q}\right|
         \le \exp(-2TJ^{2/3}).
\end{equation}
\end{lemma}

The proof occupies this section and Section~\ref{sec:branch}.
The support condition gives complete mean absolute value at most
$J^2$ and complete second moment at most $J^2 U_i$. A shift can
preserve the support only if it belongs to the difference of two
copies of $S_{a,q}$, a progression of length at most $2LJ^2$. We
first estimate the joint cost of such shifts.

\subsection{Recovery from two rational frequencies}\label{sec:two}
For any subset of slots take progressions $D_{a,q}$ modulo $q$
of length at most $2LJ^2$ and nonzero step, fixed before sampling.
For a slot in block $i$ write $C_{a,q}=U_i\one_{D_{a,q}}$.
Use $e(x)=\exp(2\pi\mathrm i x)$ and
$\widehat C(t)=q^{-1}\sum_{v\bmod q} C(v)e(-tv/q)$.
Let $\dist{\theta}$ denote distance to the nearest integer. Put
\[
 B_H(\theta)=\min\left(2,\frac{1}{2H\dist{\theta}}\right)
 \quad(\theta\notin\Z),\qquad B_H(\theta)=2\quad(\theta\in\Z).
\]
For $H\ge X^{\delta/2}$ define
\begin{equation}\label{eq:maj}
 \mathcal M_H(\bq)=
 \sum_{0\le t_a<q_a}
   \prod_a\abs{\widehat C_{a,q_a}(t_a)}
   \ B_H\left(\sum_a\frac{t_a}{q_a}\right),
\end{equation}
summing over the full tuple of frequencies.

\begin{lemma}\label{lem:two}
We have $\E_{\bq}\mathcal M_H(\bq)^2\le\exp(o(A))$ uniformly.
For each fixed sample the same $\mathcal M_H(\bq)$ dominates
\[
 \frac1H\sum_{k\in I_0\cap\Z}\prod_a C_{a,q_a}(k+v_a)
\]
simultaneously for all intervals $I_0$ of length $H$ and integral
translations $v_a$.
\end{lemma}

\begin{proof}
Fourier inversion and the geometric sum over $I_0$ give the domination,
since translations change only phases. We have
\begin{equation}\label{eq:fourier}
 \max_t\abs{\widehat C_{a,q}(t)}\le2J^2,\qquad
 \sum_{t\bmod q}\abs{\widehat C_{a,q}(t)}\ll U_i J .
\end{equation}
After reindexing by the progression step, the geometric sum bound at
nonzero frequency $t$ is $U_i/(2\min(t,q-t))$. Also $\log q\le 2J$
for large $X$.

Expand the square of \eqref{eq:maj}. The two frequencies are
$\theta=\sum_a t_a/q_a$ and $\theta'=\sum_a t'_a/q_a$.
If either has distance at least $X^{-\delta/4}$ from $\Z$, the total
contribution is at most
\[
 O(X^{-\delta/4})\prod_{i=1}^D (C U_i J)^{2b}\le X^{-\delta/5}
\]
for an absolute $C$ by \eqref{eq:fourier}, since $b\sum_i\rho_i=o(T)$ and
$Db\log J=o(L)$. For the remaining pairs classify the terms by their
support $\{a\mid(t_a,t'_a)\ne(0,0)\}$. The empty support contributes
$\exp(o(A))$.

Take the first $16b$ slots of the support, or all of it if smaller.
Fix all primes and frequencies outside this initial set. Each of the
two rational sums contributed by the initial set must lie modulo one
in a fixed arc of length $2X^{-\delta/4}$. Its denominator is at most
$(L^2)^{16b}=L^{32b}$. Two different such rationals modulo one have
distance at least $L^{-64b}>2X^{-\delta/4}$. Hence there is at most
one possible pair of sums.

Let $P$ be the product of these initial primes. Each divides at least
one of the two reduced denominators, since at least one of its local
indices is nonzero. Both denominators divide $P$, so their least
common multiple recovers $P$. Disjointness of the prime sets identifies
the slot of each prime. Multiplication of either sum by $P$ and
reduction modulo $q_a$ then recovers $t_a$ or $t'_a$, since $P/q_a$
is a unit modulo $q_a$.

Thus each initial slot in block $i$ costs at most
$(2J^2)^2 J/U_i=4J^5/U_i$, including the sampling probability.
If later active slots exist and the last initial block is $i_*$,
the initial factors contribute at most $\exp(o(A))L^{-16b\rho_{i_*}}$.
By the second part of \eqref{eq:fourier} the later factors cost at most
\[
 \exp(o(A)) L^{2b\sum_{i\ge i_*}\rho_i}
 \le \exp(o(A)) L^{3b\rho_{i_*}}.
\]
If there are no later slots the initial contribution is already at most
$\exp(o(A))$. Inactive coefficients, powers of $J$ and the at most
$2^{Db}$ supports together cost $\exp(O(Db\log J))=\exp(o(A))$.
\end{proof}

\section{Differencing the centered factors}\label{sec:branch}
\subsection{The quantity to be estimated}
Fix a block $i$ and put $\rho=\rho_i$, $r=D-i$. For $0\le j\le r$,
the tail consists of any slots in blocks $i+1,\dots,i+j$ with their
prescribed support progressions. Fix $0\le\ell\le b2^{-j}$ integral.
Take $\ell$ further disjoint sets of primes in $[LU_i,2LU_i]$,
called center sets, each disjoint from the tail sets and of size at least
\begin{equation}\label{eq:size}
 \floor{\frac{U_i}{J\,2^{r-j}}}.
\end{equation}
Write $\bp=(p_1,\dots,p_\ell)$ for the independent center sample.
For each center take a function $f_{a,p}$ of period $p^2$, complete
mean zero and complete mean absolute value at most $2J^2$. Put
\[
 F(x)=\E_{\bp}\prod_{a=1}^\ell f_{a,p_a}(x).
\]
All empty products equal one. Let $M$ be coprime to every relevant
prime and satisfy
\begin{equation}\label{eq:budget}
 M\le L^{8b+4b2^{-j}} .
\end{equation}
Fix $N\ge X^{3\delta/4}$. For a sample $\bq$ of the tail primes, put
\[
 Z(\bq)=\sup\left|\cA\left(F\prod_{a\ {\rm in\ tail}}g_{a,q_a}\right)\right|,
 \qquad
 \cA(w)=\frac{M}{N}\sum_{\substack{x\in I'\cap\Z\\x\equiv u\bmod M}}w(x).
\]
The inner supremum is over $u$, intervals $I'$ of length at most $N$,
the center functions, and the tail functions of Lemma~\ref{lem:mean}
with the prescribed support progressions. These choices may depend
on $\bq$. The modulus, prime sets, support progressions and $N$ are
fixed before the sample. Let $Z_j(\ell)$ be the supremum of
$(\E_{\bq}Z(\bq)^2)^{1/2}$ over these fixed data, keeping $i$ fixed.
All suprema are finite, since each center function is bounded by
$2J^2p^2$.

\begin{lemma}\label{lem:rec}
The initial bounds are
\begin{equation}\label{eq:base}
 Z_0(0)\le2,\qquad Z_0(\ell)\le X^{-\delta/2}\quad(1\le\ell\le b).
\end{equation}
For $1\le j\le r$ we have
\begin{equation}\label{eq:rec}
 Z_j(\ell)^2\le \exp(A)L^{b\rho_{i+j}}
         \sum_{d=0}^\ell L^{-\rho d}Z_{j-1}(2\ell-2d).
\end{equation}
\end{lemma}

\begin{proof}
For $j=0$, $\ell=0$ the estimate follows by counting points in a
progression. For $\ell>0$, condition on the center primes. Their
complete mean is zero by the Chinese remainder theorem. Counting
each class with error at most one, the error in the normalized sum
is at most
\[
 L^{12b}N^{-1}(2J^2L^4)^b\le X^{-\delta/2}.
\]
Here $p\le L^2$ and $b\le\delta T/1000$.

\paragraph{Removing one block.}
For fixed $\bq$ let $G$ be the product from the last block $i+j$,
$B$ the product of its prime squares and $P$ the remaining product,
including $F$. Set $K=N/(MB)$. Split $x=u+My$ by $y\bmod B$.
Cauchy--Schwarz in these classes gives
\begin{equation}\label{eq:cs}
 |\cA(GP)|^2\le
 (J^2U_{i+j})^b\frac1K\sum_{|k|\le K}
        \cA_k\bigl(P(x)\overline{P(x+kMB)}\bigr),
\end{equation}
where $\cA_k$ uses $I'\cap(I'-kMB)$ with the same normalization.
Indeed, $B^{-1}\sum_{y\bmod B}|G(u+My)|^2\le (J^2U_{i+j})^b$ by
coprimality and the complete second moments. Expanding the other
sum of squares counts precisely the ordered pairs differing by $kMB$.
The normalization is $B(M/N)^2=(1/K)(M/N)$. In particular the sum
on the right is real and nonnegative.

\paragraph{Sampling the two copies.}
Expand the two independent copies of the center sample. For a specified
set $E$ of exactly $d$ coincidences the probability is at most
$(J^3/U_i)^d$ by \eqref{eq:size} and $2^D\le J^{1/100}$.
In each coincident slot choose its common prime uniformly. For each
other slot with $m$ primes, choose a uniform subset of size
$h=\floor{m/2}$ and take independent uniform samples from the subset
and its complement in that order. For any distinct ordered pair the
probability is
\[
 \frac{h(m-h)}{m(m-1)}\,\frac1{h(m-h)}=\frac1{m(m-1)}.
\]
This gives exactly the conditional law. The two parts each have
size at least $\floor{U_i/(J\,2^{r-j+1})}$. Thus, after conditioning
on the partitions, there are $2\ell-2d\le b2^{-(j-1)}$ independent
centers. Translation and conjugation preserve the mean conditions.

\paragraph{Coincident primes and remaining tail.}
Write $Q=\prod_{a\in E}p_a^2$ and $M'=MQ$. Since
$Q\le L^{4b2^{-j}}$, the new modulus satisfies \eqref{eq:budget}
at level $j-1$. No prime still being sampled divides $M'$.
The normalized progression sum is the average over the $Q$ refinements
modulo $M'$. In each refined class the coincident factors are constant.
Averaging their absolute values over these classes gives
\[
 c(k)=\prod_{a\in E}c_a(k),\qquad
 c_a(k)=p_a^{-2}\sum_{v\bmod p_a^2}
       |f_{a,p_a}(v)f_{a,p_a}(v+kMB)|.
\]
The function $c$ has period $Q$. Since $\gcd(MB,Q)=1$, the complete
mean of each $c_a$ equals the square of the complete mean of
$|f_{a,p_a}|$. By the Chinese remainder theorem,
$Q^{-1}\sum_{v\bmod Q}c(v)\le(4J^4)^d$.

For a remaining tail slot in block $v$ write
\[
 g_{a,q}(x)\overline{g_{a,q}(x+kMB)}
     =C_{a,q}(k)\,\widetilde g_{a,q,k}(x),\qquad
 C_{a,q}(k)=U_v\one_{kMB\bmod q\in S_{a,q}-S_{a,q}}.
\]
Take $\widetilde g$ to be zero if the indicator vanishes, and the
product divided by $U_v$ otherwise. It has the original support
constraint and supremum bound. With $\bq'$ the remaining tail sample,
the refined average after these extractions is bounded by the
corresponding $Z'(\bq')$ at level $j-1$, independently of $k$ and
the refined class.

\paragraph{Uniformity over refinements.}
The center functions in the supremum may depend on $\bq'$, so we use
\[
 C_*(\bq')=\max_{v\bmod Q}\frac QK
   \sum_{\substack{|k|\le K\\k\equiv v\bmod Q}}
       \prod_{a\ {\rm remaining}} C_{a,q_a}(k).
\]
Grouping by $k\bmod Q$ bounds the cost after extraction by
$(4J^4)^d C_*(\bq') Z'(\bq')$. In fact the factor left by the
maximum is precisely $Q^{-1}\sum_v c(v)$. We claim
\begin{equation}\label{eq:cstar}
 \E_{\bq'} C_*(\bq')^2\le \exp(o(A)).
\end{equation}
Write $k=v+Qz$. The interval for $z$ has length
$H=2K/Q\ge X^{\delta/2}$ by \eqref{eq:budget} and
$B,Q\le L^{4b}$. For each remaining prime $q$, the function
$C_{a,q}(v+Qz)$ is a translate modulo $q$ of $C_{a,q}(Qz)$, since
$q\nmid Q$. The latter has support in a progression of length at most
$2LJ^2$ since $q\nmid MBQ$. With the last block, coincident primes and
partitions fixed, these progressions are specified before sampling
$\bq'$. The same majorant \eqref{eq:maj} gives
$C_*(\bq')\le2\mathcal M_H(\bq')$ for all classes at once.
Lemma~\ref{lem:two} proves \eqref{eq:cstar}.

All these bounds are uniform over the functions in the inner supremum.
Take the supremum in \eqref{eq:cs} after the indicated bounds and
then average the squared left hand side. Conditional on the last block,
the repeated primes and the partitions, the new center sets, the new
modulus and the remaining support constraints are independent of $\bq'$.
Cauchy--Schwarz yields
\[
 \E_{\bq'} C_*(\bq')Z'(\bq')\le
   \exp(o(A))\,Z_{j-1}(2\ell-2d).
\]
The contribution for $d$ coincidences is thus bounded by
\[
 (J^2U_{i+j})^b\binom{\ell}{d}(J^3/U_i)^d
    (4J^4)^d\exp(o(A))\, Z_{j-1}(2\ell-2d).
\]
Apart from $U_{i+j}^b U_i^{-d}$ the cost is at most
$\exp(O(b\log J)+o(A))\le\exp(A)$. This gives \eqref{eq:rec},
including $\ell=0$.
\end{proof}

\subsection{Solving the recurrence}
For all admissible $j,\ell$ we have
\begin{equation}\label{eq:solution}
 Z_j(\ell)\le \exp(2A)
       L^{-\rho\ell/2+b\sum_{v=1}^j2^{v-j-1}\rho_{i+v}} .
\end{equation}
The case $j=0$ follows from \eqref{eq:base} and $bJ\le\delta L/1000$.
Substitute the induction hypothesis in \eqref{eq:rec}. For each $d$,
\[
 -\rho d-\rho(2\ell-2d)/2=-\rho\ell .
\]
The factor $\ell+1\le b+1$ is at most $\exp(A)$. Taking the square
root halves the previous tail sum and adds $b\rho_{i+j}/2$, giving
\eqref{eq:solution}.

Put $r=D-i$ and $m_i=\floor{b2^{-r}}$. The positive part of the
exponent of $L$ at $j=r$ is at most
\[
 b2^{-r-1}\rho\sum_{v\ge1}(2/32)^v=b2^{-r}\rho/30 .
\]
For large $X$, $m_i\ge b2^{-r}/2$ uniformly in $i$. The net exponent
is at most $-13b2^{-r}\rho/60$. By \eqref{eq:scalelimits},
\begin{equation}\label{eq:gain}
 Z_r(m_i)\le\exp(-10TJ^{2/3}).
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:mean}]
Expand each slot into its complete mean and its centered part.
Call the latter choices active. A centered function has mean absolute
value at most $2J^2$. If every block has fewer than $m_i$ active
slots then there are fewer than $2b$ active slots in total. Fix their
primes. Whenever any slot is active the complete mean vanishes, and
the same residue count as in \eqref{eq:base} bounds the error by
\[
 N^{-1}(2J^2L^4)^{2b}(J^2)^{Db}\le X^{-\delta/2}.
\]
The constant term has only a rounding error of size $O((J^2)^{Db}/N)$.

Otherwise take the first block $i$ with at least $m_i$ active slots.
Keep $m_i$ as centers. Fix all other active primes up to and including
block $i$. There are fewer than $2b$ of these since
$\sum_{k<i}m_k\le b$. Refine to the product of their squares, at most
$L^{8b}$. Averaging the absolute values extracted from the refined
classes costs at most $(2J^2)^{2b}$. Expand every later centered factor
back into the original function minus its mean. For each resulting
term the later nonconstant factors form a tail with $r=D-i$.
The center sets satisfy \eqref{eq:size} at $j=r$. Cauchy--Schwarz
in the tail sample bounds the mean of $Z(\bq)$ by $Z_r(m_i)$.
The factors from the means, the refinements and at most $3^{Db}$
terms cost $\exp(O(Db\log J))=\exp(o(A))$ in total.
Equations~\eqref{eq:scalelimits} and \eqref{eq:gain} give
\eqref{eq:mean}.
\end{proof}

\section{Assigning distinct primes to the labels}\label{sec:weight}
\begin{proof}[Proof of Theorem~\ref{thm:cover}]
Distribute the $t$ slots among the $D$ blocks of capacity $b$.
Give each slot in block $i$ a set of $\ceil{2U_i/J}$ inert primes in
$[LU_i,2LU_i]$. The intervals are disjoint for large $X$. Each block
requires $O(bU_i/J)=o(LU_i/J)$ primes, while the prime number theorem
gives $\gg LU_i/J$ in the required class. This suffices even after
avoiding $O(L)$ specified primes, since $U_i\ge\exp(J^{7/8})$.
We may delete one prime per slot and retain at least $U_i/J$ choices.
All primes exceed $LJ^2$.

Use the nonnegative weight
\begin{equation}\label{eq:weight}
 W(n)=\frac1{t!}\sum_{\pi}\prod_a
           \E_{q\in\cP_a}\frac{q^2}{q-1}\one_{q\parallel n-\pi(a)},
\end{equation}
where $\pi$ runs over bijections from slots to labels.
For fixed sampled primes and $n$, each slot can realize at most one
label by distinctness modulo $q$. Hence at most one permutation
contributes. This gives the required support and
$W(n)\le(4LU_1)^t/t!=X^{o(1)}$. Indeed for $t>0$ the logarithm of
this upper bound is at most
\[
 t\rho_1 J+t\log(4eJ)+t\log(T/t)=o(L),
\]
using $t\le Db$, $D\rho_1=o(1)$ and $t\log(T/t)\le T/e$.

On writing $n=a_0+Mx$, apply inclusion and exclusion on the missing
labels, equivalently Ryser's formula \cite{Ryser}. For $V\subseteq\cL$
put
\[
 g_{j,q,V}(x)=\frac{q^2}{4L(q-1)}
       \sum_{s\in V}\one_{q\parallel a_0+Mx-s}.
\]
Then
\[
 W(a_0+Mx)=\frac{(4L)^t}{t!}
     \sum_{V\subseteq\cL}(-1)^{t-|V|}
           \prod_j\E_{q\in\cP_j}g_{j,q,V}(x).
\]
Indeed each map from slots to labels contributes the alternating sum
over sets containing its image, zero unless it is onto. At most one
indicator in $g$ is nonzero, so $|g|\le U_i$ for a slot in block $i$.
Its support modulo $q$ lies in a progression of step $M^{-1}$ with
at most $LJ^2$ terms. Its complete mean is $|V|/(4L)$, since each
label has $q-1$ admissible lifts modulo $q^2$.

The interval for $x$ has length $|I|/M\ge X^{3\delta/4}$ for large $X$.
In \eqref{eq:mean} the constant terms sum to one after scaling,
by the same identity with every matrix entry equal to one. The total
normalized error is at most
\[
 \frac{(8L)^t}{t!}\exp(-2TJ^{2/3})\le\exp(-TJ^{2/3}),
\]
since the logarithm of the prefactor is $O(DT\log J)$.
The empty case uses $W=1$ and just the rounding error.
\end{proof}

\section{The first congruence and the short list}\label{sec:sieve}
\subsection{Sieve estimates}
We state the Rosser--Iwaniec sieve in the form used here
\cite[Theorem~1]{Iwaniec}, \cite[Lemma~2]{Matomaki}.
For a finite family with nonnegative weights, give each sieving prime
$p<z$ a local divisibility test. Suppose the total weight failing all
the tests indexed by the primes dividing a squarefree $a$ is
$Yg(a)+r_a$, with $g$ multiplicative, $g(1)=1$ and $0\le g(p)<1$.
Assume that for $2\le w<y\le z$,
\begin{equation}\label{eq:dimension}
 \prod_{w\le p<y}(1-g(p))^{-1}\le
 \left(\frac{\log y}{\log w}\right)^\kappa
 \left(1+\frac{C}{\log w}\right).
\end{equation}
Write $V_g(z)=\prod_{p<z}(1-g(p))$ and use level $Q=z^\tau$.
The weight passing all tests is
$O_{\kappa,\tau,C}(YV_g(z)+\sum_{a<Q}|r_a|)$ for the fixed positive
parameters used below. In dimension one and for fixed $2<\tau\le3$
it is at least
\begin{equation}\label{eq:lower}
 YV_g(z)\left(\frac{2e^\gamma}{\tau}\log(\tau-1)+o(1)\right)
    -O\left(\sum_{a<Q}|r_a|\right),
\end{equation}
where $\gamma$ is Euler's constant. See also \cite[(2.5)]{MZA}
for the linear lower function. Both sums involve only squarefree
products of the sieving primes. These inequalities apply to arbitrary
nonnegative weights by summing the pointwise sieve inequalities,
using as sieve variable the product of the primes whose tests fail.

All instances of \eqref{eq:dimension} follow from Mertens' estimates
in the two classes modulo four. Inert primes with at most two excluded
classes contribute dimension at most one. Adding one exclusion for
each prime congruent to $1\bmod4$ contributes at most another $1/2$.
Omitting primes or decreasing the densities preserves the same bound.

\subsection{Keeping both endpoints available}
Take $0<\delta<1/40$, to be fixed absolutely in
Section~\ref{sec:last}. Put
\[
 R=D,\qquad W_0=\floor{\frac{c_0LR}{\sqrt{\log R}}},
 \qquad Z_0=L/R,\qquad U=L^{1/10},
\]
with $c_0>0$ sufficiently small in terms of $\delta$.
Since $R\asymp\log J$, it suffices to handle every $1\le d\le W_0$.
First choose an integer $u$ such that
\begin{equation}\label{eq:u}
 -8W_0\le u\le-6W_0,\qquad u\equiv1\pmod4,\qquad
 p\nmid u(4d-u)\quad(p\le U,\ p\ {\rm inert}).
\end{equation}
Sieve the progression $u\equiv1\bmod4$ with the classes $0,4d$
excluded at each inert $p\le U$, counting coincident classes only once.
Take cutoff $U+1$ and level $(U+1)^3$ in \eqref{eq:lower}, omitting
primes above $U$. The main term is $\gg W_0/\log U$. Each remainder
is $O(2^{\omega(a)})$, by counting the excluded classes, where
$\omega$ counts distinct prime factors. Their sum is $O(U^3\log U)$
since $2^{\omega(a)}$ is bounded by the divisor function. This proves
\eqref{eq:u}, uniformly in $d$.

Retain every inert prime $p\le Z_0$ except those dividing $u(4d-u)$.
There are $O(1)$ omitted primes, since each exceeds $U$ and
$|u(4d-u)|\ll W_0^2$. Set
\[
 M_0=32\prod_{p\ {\rm retained}}p^{1+\floor{\log(12W_0)/\log p}} .
\]
Thus $\log M_0\ll\pi(Z_0)\log(12W_0)\ll Z_0=o(L)$.
Fix a class $u_0\bmod M_0$ by $4n\equiv u\pmod{M_0/32}$ together
with the following condition modulo $32$.
\[
\begin{array}{c|ccccc}
 d &0\bmod4&1\bmod4&3\bmod4&6\bmod8&2\bmod8\\ \hline
 {\rm condition}& n\equiv1& n\equiv2& n-d\equiv2& n-d\equiv4& n-d\equiv8
\end{array}
\]
Both endpoints have odd part $1\bmod4$. The respective pairs of
$2$-adic valuations are $(0,0),(1,0),(0,1),(1,2),(1,3)$.
No retained prime divides either endpoint.

\subsection{Counting the remaining shifts}
For $1\le s<d$ put $h_s=4s-u$. We have $0<h_s\le12W_0$ and
$h_s\equiv3\pmod4$. If a retained prime occurs in $h_s$ to odd
order, it occurs to that same order in $n-s$ since its power in $M_0$
exceeds $12W_0$. Remove all such shifts and call the set left $\cL$.

The number of shifts for which an omitted prime divides $h_s$ is
$O(1+W_0/U)$. For every other remaining shift some inert prime
$q>Z_0$ occurs to odd order. Since $Z_0^2>12W_0$, it occurs once and
is the only prime factor above $Z_0$. Write $h_s=qv$, where
$v\le12W_0/Z_0$ and every inert valuation in $v$ is even. Thus $v\in\B$
by the theorem on sums of two squares. For $V\ge3$ we have
\[
 \sum_{\substack{v\le V\\v\in\B,\ v>0}}\frac1v
 \le 2\prod_{\substack{p\le V\\p\equiv1\bmod4}}(1-1/p)^{-1}
        \prod_{p\ {\rm inert}}(1-1/p^2)^{-1}\ll\sqrt{\log V}.
\]
For each $v$ there are $O(W_0/(vJ))$ possible primes $q$, uniformly
since $12W_0/v\ge Z_0$ and $\log Z_0\sim J$. Each product determines
at most one shift. Consequently
\begin{equation}\label{eq:list}
 |\cL|\ll 1+W_0/U+(W_0/J)\sqrt{\log R}
      = O(c_0TR)+o(T) .
\end{equation}
Choose $c_0$ sufficiently small in terms of $\delta$ to ensure
$|\cL|\le Db$. Also $W_0<LJ$ eventually.
For the weight \eqref{eq:weight} on these labels, $W(n)>0$ in the
chosen progression implies $(n-d,n)\cap\B=\varnothing$.

\begin{remark}
One can obtain the full quantitative bound in
Corollary~\ref{thm:diverge} already at this point without any sieve
at the endpoints. Take $u=1$, $d=W_0$ and retain all inert primes
up to $Z_0$, with no condition modulo $32$. The proof of
\eqref{eq:list} works directly with $4s-1$ and no omitted primes.
Apply Theorem~\ref{thm:cover} on $(2X/3,3X/4)$ and bracket the empty
interval by consecutive elements of $\B$ as in Section~\ref{sec:cover}.
\end{remark}

\section{Sieving the endpoints}\label{sec:last}
\subsection{A lower bound after removing small factors}
Let $\cH$ be the union of the prime sets in \eqref{eq:weight}, and
$\cP_0$ the inert primes outside $\cH$ not dividing $M_0$.
By the sizes and locations of the sets,
\begin{equation}\label{eq:recips}
 \sum_{\ell\in\cH}\frac1\ell\ll
   \sum_{i=1}^D\frac{bU_i/J}{LU_i}=\frac{Db}{LJ}=o(1).
\end{equation}
Write $\nu(p)=1$ if $p\mid d$ and $\nu(p)=2$ otherwise. Set
\[
 I=(0.6X,0.9X),\quad Y_0=\frac{|I|}{M_0},\quad
 z=X^{1/2-\delta},\quad \xi=X^{1/10},\quad
 V(y)=\prod_{\substack{p\in\cP_0\\p<y}}\left(1-\frac{\nu(p)}p\right).
\]
By Mertens' estimates $V(z)\gg 1/L$ and $V(\xi)\ll V(z)$ with
absolute constants.

On $n\in I$ with $n\equiv u_0\pmod{M_0}$, sieve $W(n)$ by excluding
$p\mid n(n-d)$ for $p\in\cP_0$ below $z$. Take level
$Q=X^{1-3\delta/2}$, so $\tau=\log Q/\log z=2+\delta/(1-2\delta)$.
Since $M_0Q\le X^{1-\delta}$ eventually, \eqref{eq:cover} gives for
each squarefree $a<Q$ formed from these primes the divisibility sum
\[
 Y_0\prod_{p\mid a}\frac{\nu(p)}p
        \left(1+O(\exp(-TJ^{2/3}))\right).
\]
The sum of absolute remainders is
$O(Y_0L^2\exp(-TJ^{2/3}))$, using
$\sum_{a\le X}2^{\omega(a)}/a\ll L^2$ by the divisor bound
$2^{\omega(a)}\le\sum_{r\mid a}1$. In \eqref{eq:lower},
$\log(\tau-1)\gg\delta$ uniformly for $0<\delta<1/40$.
For each such fixed $\delta$ and all sufficiently large $X$ this
leaves weight at least $c_1\delta Y_0V(z)$, with $c_1>0$ absolute.

We may also require $\gcd(n(n-d),\prod_{\ell\in\cH}\ell)=1$.
For $\ell\in\cH$, on either of the classes $n\equiv0,d\bmod\ell$
every summand selecting $\ell$ vanishes because $0<s<d<\ell$ for
each label. If its set has size $m$, the original weight on either
class equals $(m-1)/m$ times the weight with $\ell$ deleted.
Apply \eqref{eq:cover} with this deletion and the upper sieve for
$\cP_0$ below $\xi$ at level $\xi^2$. Since $M_0\ell\xi^2\le X^{1-\delta}$,
the cost, including the remainders, is $O(Y_0 V(z)/\ell)$.
By \eqref{eq:recips} the total additional loss is $o(Y_0V(z))$.

\subsection{Eliminating the remaining inert factors}
If a surviving endpoint $a=n$ or $a=n-d$ has an inert prime factor,
the number of its inert prime factors counted with multiplicity is
even, since its odd part is $1\bmod4$. All are at least $z$ and
$z^3>X$, so there are exactly two. We may write
\begin{equation}\label{eq:factor}
 a=2^\alpha vpq,\qquad z\le p\le q,\qquad p\le\sqrt X,\qquad
 v\le X^{2\delta},
\end{equation}
where $p,q$ are inert, possibly equal, $\alpha\in\{0,1,2,3\}$ is
fixed by the endpoint and all prime factors of $v$ are $1\bmod4$.

Fix the endpoint, $v$ and $p$. We may assume $p\in\cP_0$. Then
$pv$ is coprime to $M_0$ and to every prime in $\cH$. The condition
$pv\mid a$ restricts $n$ to a single progression
$n=n_*+M_0pv\,j$. On this progression require the quotient
$a/(2^\alpha pv)$ to have no odd prime factor below $\xi$ except
possibly primes in $\cH$ or dividing $M_0$. Retain the exclusions at
$p'\in\cP_0$ below $\xi$ on the other endpoint. These tests are
necessary in \eqref{eq:factor} because $q\ge z$.

The quotient varies in $j$ with step $M_0/2^\alpha$. Thus each
prime $\ell\equiv1\bmod4$ below $\xi$ excludes one class of $j$
even when $\ell\mid v$. Each $\ell\in\cP_0$ below $\xi$ excludes
exactly $\nu(\ell)$ classes, since $\ell\nmid pv$. A squarefree
product $r$ of test primes gives classes modulo $M_0pv r$ in the
original variable, whether or not $r$ is coprime to $v$.

Use the upper sieve with dimension $3/2$ and level $\xi^2$.
We have $M_0pv\xi^2\le X^{7/10+2\delta+o(1)}\le X^{1-\delta}$.
Thus \eqref{eq:cover} applies, and the sum of remainders is again
$O(L^2\exp(-TJ^{2/3}))$ times the new scale $Y_0/(pv)$. The
resulting weight is
\[
 \ll\frac{Y_0}{pv}V(\xi)
        \prod_{\substack{\ell<\xi\\\ell\equiv1\bmod4\\\ell\ {\rm prime}}}
        (1-1/\ell)
 \ll \frac{Y_0 V(z)}{pv\sqrt L}.
\]
The upper sieve here has fixed parameter $\tau=2$. Its constant and
the comparison constants are independent of $\delta$. For fixed
$\delta$ and sufficiently large $X$, Mertens' theorem gives
\[
 \sum_{\substack{z\le p\le\sqrt X\\p\ {\rm prime}}}\frac1p
 \le -\log(1-2\delta)+o(1)\ll\delta,\qquad
 \sum_{\substack{v\le X^{2\delta}\\
       \ell\mid v\ \Rightarrow\ \ell\equiv1\bmod4\ {\rm for\ primes}\ \ell}}
       \frac1v\ll\sqrt{\delta L}.
\]
The second estimate follows by extending the sum to the Euler
product over primes $1\bmod4$ up to $X^{2\delta}$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Summing over both endpoints, the weight of \eqref{eq:factor} is
at most $C_1\delta^{3/2}Y_0V(z)$ with an absolute $C_1$. Fix
$\delta>0$ so small that $C_1\sqrt\delta<c_1/2$, and then choose
$c_0$ in \eqref{eq:list}. For all sufficiently large $X$, a weight
$\gg\delta Y_0V(z)$ remains on pairs with no inert prime factors.
Since $M_0=X^{o(1)}$, $V(z)\gg 1/L$ and $\sup W\le X^{o(1)}$,
there are at least $X^{1-o(1)}$ distinct $n$.

Both endpoints are sums of two squares. To obtain a primitive
representation when the valuation at $2$ is at most one, factor in
$\Z[\mathrm i]$, taking the full power of just one of the two conjugate
factors of every split prime and using $1+\mathrm i$ at most once.
No rational prime divides the resulting Gaussian integer. The parity
choices give exactly the claimed primitivity. Finally $d\le W_0=o(X)$
and $n\in I$, so the two endpoints lie in $(X/2,X)$. All the
interior shifts were excluded in Section~\ref{sec:sieve}.
\end{proof}

\paragraph{Use of computational tools.}
OpenAI Codex assisted with the preparation and checking of this
manuscript and with Lean proofs of selected finite estimates.
The Lean checks include the recovery of two local frequencies,
the block differencing inequality \eqref{eq:cs}, the law of the
random partition, the collision cost and the deduction of
\eqref{eq:solution} from the recurrence. The full analytic estimates
and the endpoint sieve are proved here on paper.

\paragraph{Lean source.}
The Lean~4.31.0 proofs and instructions for checking them are available at\\
\href{https://github.com/mengxing2514/exact-gaps-lean/tree/02a88cd3b0cd4c484ef0343fc79373d97f230c29}{\nolinkurl{github.com/mengxing2514/exact-gaps-lean}},
commit~\href{https://github.com/mengxing2514/exact-gaps-lean/tree/02a88cd3b0cd4c484ef0343fc79373d97f230c29}{\texttt{02a88cd}}.

\clearpage
\begingroup
\raggedright

\endgroup
\end{document}